\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{hyperref}
\newtheorem{theorem}{Theorem}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\D}{D_{\mathrm{aff}}}
\newcommand{\eps}{\varepsilon}
\title{Point degrees in projective lattices\\and an affine deficit of nine}
\author{Ben Lund\thanks{Institute of Mathematics and Interdisciplinary Sciences,
  Xidian University, Xi'an, 710071, China. Email:
  \href{mailto:lund.ben@gmail.com}{\texttt{lund.ben@gmail.com}}.}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
The Strong Dirac conjecture asserts that every noncollinear set of $n$ points
in the real plane contains a point incident to at least $n/2-C$ spanned lines,
for some absolute constant $C$. We construct an arrangement of $2328$ real
affine lines in which no line contains more than $1155$ distinct finite
intersection points, a deficit of $9$ from $n/2$. Adjoining the line at
infinity and applying projective duality gives a set of $2329$ points with
maximum degree $1156$, establishing that $C\ge 17/2$. The largest previously
known deficit was $7/2$.

The construction consists of the projective images of primitive vectors in
a ball in the body-centered cubic lattice. We show that this construction
cannot be generalized to obtain arbitrarily large examples with positive
deficit, even allowing the lattice and the shape of the body to vary. More
precisely, for primitive projective lattice points in a growing origin-symmetric
convex body in $\R^3$, we prove the sharp asymptotic lower bound
$\bigl(11\zeta(3)/(16\zeta(2))-o(1)\bigr)n=(0.5023995\ldots-o(1))n$
on the maximum degree, attained asymptotically by Euclidean balls.
\end{abstract}

\noindent{\small\textit{2020 Mathematics Subject Classification.}
Primary 52C30. Secondary 52C10, 52C07, 11H06.\par}

\section{Introduction}
How small can the largest number of lines spanned through a point of a
noncollinear set be? Dirac~\cite{Dirac} asked this question for $n$ points
in the real plane. Write $D(P)$ for the maximum, over $p\in P$, of the
number of distinct lines joining $p$ to other points of $P$. The
\emph{Strong Dirac conjecture}, in the form recorded by Brass, Moser and
Pach~\cite[p.~313]{BMP}, asserts that there is an absolute constant $C$
such that
\[
                         D(P)\ge n/2-C.
\]
Equivalently, by projective duality, some line in every nonconcurrent
arrangement of $n$ real projective lines contains at least $n/2-C$
distinct vertices. We call $n/2-D(P)$ the \emph{projective deficit}.

Akiyama, Ito, Kobayashi and Nakamura~\cite{AIKN} constructed sets with
$D(P)\le\lfloor n/2\rfloor$ for all $n\ge8$ outside the progression $n=12j+11$, $j\ge4$. Hughes~\cite{Hughes} filled the remaining cases. The more
delicate question is how far below $n/2$ the maximum can fall.
Felsner's construction~\cite[p.~86]{Felsner}, discussed by
Gr\"unbaum~\cite{Grunbaum}, gives $12k+7$ points with maximum degree
at most $6k+2$. Hughes~\cite{Hughes} obtained infinite families with
deficit $5/2$ using eight directions. A larger deficit occurs in
Silva's sporadic arrangement of $51$ lines~\cite[Sec.~6]{Silva}, where
the maximum degree is $22$ and the deficit is $7/2$.

For pseudolines the deficit can grow linearly. Lund, Purdy and
Smith~\cite[Theorem~3]{LPS} constructed arrangements of $18j+7$
projective pseudolines with at most $8j+2$ vertices on each pseudoline.
Their deficit is at least $j+3/2$.

Here we obtain a projective deficit of $17/2$ with straight lines, so
any constant $C$ in the conjecture must be at least $17/2$.
The construction comes from a lattice ball. Theorem~\ref{main} shows
why it cannot be repeated at arbitrarily large scales. Even if we vary the
shape of the origin-symmetric convex body, the deficit eventually becomes
negative as the body grows in all three lattice directions.

\newpage
\section{Two degree bounds}
For an arrangement of $n$ real affine lines, let $\D$ denote the maximum
number of distinct finite vertices on a line. Its \emph{affine deficit}
is $n/2-\D$. In the construction below, adjoining the line at infinity
adds one line and one vertex to each original line.

\begin{theorem}\label{finite}
There is a nonconcurrent arrangement of $2328$ real affine lines in $148$
directions with $\D=1155$, giving affine deficit $9$. Completing the lines
projectively and adjoining the line at infinity gives $2329$ lines with
maximum degree $1156$ and projective deficit $17/2$.
\end{theorem}

Let $\Lambda\subset\R^3$ be a full-rank lattice. A nonzero vector in $\Lambda$
is primitive if it is not an integer multiple, by a factor greater than one,
of another lattice vector. Write $[p]$ for the projective point represented
by $p$. For a compact convex body $K=-K$ with nonempty interior put
\[
 P_K=\{[p]:p\in K\cap\Lambda\text{ primitive}\},\qquad
 g_K(x)=\frac{\vol(K\cap(K-x))}{\vol(K)}.
\]
The representatives $p$ and $-p$ give one point. For instance, in $\Z^3$
the point $[2:4:6]$ has primitive representatives $\pm(1,2,3)$.
We say that the bodies grow if their third successive minimum
\[
 \lambda_3(K,\Lambda)=\min\{t>0:tK\text{ contains three independent lattice vectors}\}
\]
tends to zero. This includes dilates of every fixed body and allows the shape
to vary.

\begin{theorem}\label{main}
As $\lambda_3(K,\Lambda)\to0$, writing $n=|P_K|$, we have
\[
 \frac{D(P_K)}{n}
 =\frac{\zeta(3)}{\zeta(2)}
 \left(1-\min_{u\in\partial K}g_K(u)\right)+o(1)
 \ \ge\ \frac{11\zeta(3)}{16\zeta(2)}-o(1).
\]
For balls the ratio tends to $11\zeta(3)/(16\zeta(2))$. In every case the projective deficit tends to $-\infty$.
\end{theorem}
Here $\zeta(s)=\sum_{j\ge1}j^{-s}$. The constant exceeds $1/2$, as is seen
already from $\zeta(3)>\sum_{j=1}^{12}j^{-3}$ and
$\zeta(2)<\sum_{j=1}^{12}j^{-2}+1/12$.
The formula also holds for the dual affine arrangement in
any chart. Each remaining line loses at most one vertex at infinity.
Discarding the line at infinity itself, if present, changes the size by one.
Section~\ref{reach} gives arbitrarily many points whose degrees differ from
$D(P_K)$ by at most $\eps n$ for any fixed $\eps>0$ and sufficiently large $n$,
so discarding even a maximizing line has negligible effect on the ratio.

\newpage
\section{The construction}
Take $\Lambda=\{(a,b,c)\in\Z^3:a\equiv b\equiv c\pmod 2\}$ and the closed
ball of squared radius $306$ about zero. Use the projective equations
$ax+by=cz$ of its nonzero vectors, identifying proportional equations.
For an ordinary primitive integer triple the first positive multiple in
$\Lambda$ is the triple itself if all entries are odd, and twice the triple
otherwise. Thus the squared norm cutoff for ordinary primitive triples is
$306$ if $abc$ is odd and $\lfloor306/4\rfloor=76$ otherwise. By Theorem~\ref{main}, replacing $306$ by $R^2$ and letting
$R\to\infty$ gives $\D/n\to11\zeta(3)/(16\zeta(2))$.

\begin{proof}[Proof of Theorem~\ref{finite}]
The following Python 3.9+ code checks the entire construction using integer
arithmetic. We take the lexicographically positive representative of each
sign pair. Signed permutations preserve the set projectively, so it suffices
to test the sorted absolute triples. Distinct projective joins through $p$
are counted by reducing $p\times q$ to primitive form up to sign. Reflecting
the third coordinate to obtain the line coefficients preserves the count.
\begin{small}
\begin{verbatim}
from itertools import product
from math import gcd
def prim(x,y,z):
    g = gcd(x,y,z)
    if (x,y,z) < (0,0,0):
        g = -g
    return (x//g,y//g,z//g)
P = [(a,b,c) for a,b,c in product(range(-17,18),repeat=3)
     if (a,b,c) > (0,0,0) and gcd(a,b,c)==1
     and a*a+b*b+c*c <= (306 if a*b*c%2 else 76)]
R = {tuple(sorted(map(abs,p))) for p in P}
def degree(p):
    a,b,c = p
    return len({prim(b*t-c*s,c*r-a*t,a*s-b*r)
                for r,s,t in P if (r,s,t)!=p})
D = {p:degree(p) for p in R}
assert (len(P),len(R),D[0,0,1]) == (2329,133,148)
assert [p for p in R if D[p]==max(D.values())] == [(1,3,17)]
assert D[1,3,17] == 1156
\end{verbatim}
\end{small}
The line at infinity corresponds to $(0,0,1)$. Its $148$ vertices give
the directions. Each other line loses precisely its point at infinity on
passing to the affine chart. For instance $x+3y=17$ attains $1155$.
Thus $2328/2-1155=9$ and $2329/2-1156=17/2$.
\end{proof}

\newpage
\section{Counting projective lines in a quotient lattice}
We prove Theorem~\ref{main}. Invertible linear transformations applied to both
the body and the lattice preserve the incidence structure, the successive
minima and all overlap ratios. We first choose coordinates in which counting
lattice points will be uniform even for bodies of large eccentricity.

\subsection{Coordinates adapted to the body}
We may take $\Lambda=\Z^3$ and, for an absolute constant $c>0$,
\begin{equation}\label{box}
 cQ\subseteq K\subseteq Q,\qquad
 Q=[-A,A]\times[-B,B]\times[-C,C],\qquad A\ge B\ge C\to\infty.
\end{equation}
Indeed, send a triple in $K$ of maximum absolute determinant to the standard
basis, transforming the lattice with it. The transformed body contains the
convex hull of $\{\pm e_i:1\le i\le3\}$ and lies in the unit cube, since
replacing any basis vector by a point of the body cannot increase the
absolute determinant. Its Euclidean inradius and circumradius are therefore
bounded below and above by absolute positive constants.

Choose a shortest nonzero lattice vector and project the lattice orthogonally
onto its perpendicular plane. Repeat in this plane and finally in dimension
one. Each shortest vector is primitive and extends to a lattice basis
(by the Euclidean algorithm on its coordinates). Thus each projection
is a lattice and the three choices lift to a basis $b_1,b_2,b_3$.
Let $\ell_i$ be the lengths at selection and $u_i$ the corresponding
orthonormal directions. Subtract integer multiples of earlier basis vectors
in reverse order to obtain
\[
 b_i=\ell_i u_i+\sum_{j<i}a_{ji}u_j,\qquad |a_{ji}|\le\ell_j/2.
\]
Minimality in the $i$th projected lattice gives
$\ell_i^2\le\ell_{i+1}^2+\ell_i^2/4$. Also
$\ell_3\le\sqrt3\,\lambda_3$, since among three independent vectors
in $\lambda_3 K$ at least one has nonzero final projection.
All three lengths thus tend to zero. The triangular matrix with columns
$b_i/\ell_i$ in the $u_j$ basis has diagonal one and bounded entries, so
its inverse is bounded as well. Hence
$\|\sum t_i b_i\|_2\asymp\max_i\ell_i|t_i|$. Passing to the basis
coordinates and sorting widths proportional to $1/\ell_i$ gives~\eqref{box}.

\subsection{One representative per oriented direction}
For primitive $p\in K\cap\Z^3$, put $\Omega_p=K\setminus(K-p)$.
Writing $\gcd(v)$ for the nonnegative gcd of the coordinates, with
$\gcd(0)=0$, we claim
\begin{equation}\label{exact}
 \deg_{P_K}([p])=\tfrac12\#\{q\in\Omega_p\cap\Z^3:\gcd(p\times q)=1\}.
\end{equation}
In a lattice basis starting with $p$, the condition says that the image
of $q$ in $\Z^3/\Z p\cong\Z^2$ is primitive. Indeed, the gcd of the
two-row minors of the matrix with columns $p,q$ is unchanged by integral
basis changes, since each new minor is an integer combination of old
minors and conversely.

A spanned line through $[p]$ gives a rational direction in the quotient.
If $q\in K\cap\Z^3$ projects to $d$ times a primitive generator, $d\ge1$,
choose $j$ modulo $d$ so that $w=(q+jp)/d$ is integral and $|j|\le d-1$.
Then $w\in K$ by symmetry and convexity. Both opposite primitive generators
therefore have lifts in $K$. Each set of lifts is a consecutive string
with step $p$, whose last member alone belongs to $\Omega_p$. Conversely
each counted $q$ is primitive and gives such a line. This proves~\eqref{exact}.

\newpage
\section{A uniform sieve}
Write $V=\vol(K)\asymp ABC$. For every fixed modulus $M$ and every
residue class, the count in a convex subset $S$ of $Q$ is
$\vol(S)/M^3+o(V)$ uniformly in $S$. To see this, replace integration
in each coordinate in turn by summation over the prescribed progression,
multiplying each sum by $M$. On each one-dimensional slice the error is at
most $2M$ since the slice is an interval. Integrating or summing the error
over the other coordinates costs $O_M(AB+AC+BC)=o(V)$ in total.
Subtraction gives the same result for $\Omega_p$.

For a prime $r$, the fraction of classes forbidden by primitivity is $r^{-3}$.
For the quotient condition in~\eqref{exact} the forbidden classes are the
$r$ multiples of $p$ modulo $r$, a fraction $r^{-2}$, since $p$ is primitive.
By the Chinese remainder theorem the surviving fractions for primes
$r\le T$ are $\prod_{r\le T}(1-r^{-s})$ for $s=3,2$ respectively.
Their limits are $1/\zeta(s)$ by unique factorization. The finite sieve alone
therefore gives, uniformly for all primitive $p$,
\begin{equation}\label{upper}
 \deg_{P_K}([p])\le\frac{V}{2\zeta(2)}(1-g_K(p))+o(V).
\end{equation}

\subsection{Large prime divisors}
For $T<r\le C$ every residue class has $O(ABC/r^3)$ representatives
in $Q$, so the total omitted by these primes in either test is
$O(V\sum_{r>T}r^{-2})=O(V/T)$. In the primitivity test a divisor $r>C$
requires $q_3=0$, costing $O(AB)=o(V)$. Thus
\[
 n=\frac{V}{2\zeta(3)}+o(V).
\]
The same primitive vector density holds in any convex subset of $Q$ with
absolute error $o(V)$, before dividing by two for signs.

For the quotient test assume $p_3\ne0$. If $C<r\le B$, then $p_3$ is
invertible modulo $r$, so $q_3$ determines the two other residues. This
costs $O(C(A/r)(B/r))$ per prime. For $r>B$ first discard the solutions of
$p_2q_3-p_3q_2=0$ at cost $O(AC)$, since $q_3$ fixes $q_2$. Otherwise
this minor has absolute value at most $2BC$ and at most two prime factors
larger than $B$ for $B>2$. For each fixed $q_2,q_3$ and each such prime,
$q_1$ lies in one residue class, giving $O(A/B)$ choices. The cost is
$O(AC)=o(V)$. Letting $T\to\infty$ after $C\to\infty$ proves equality
in~\eqref{upper} up to $o(V)$ uniformly when $p_3\ne0$.

\subsection{Reaching the smallest overlap}\label{reach}
Slicing into chords shows $g_K$ is nonincreasing along rays, so its minimum
on $K$ occurs on $\partial K$. Scale the widths in~\eqref{box} to one.
In these coordinates $g_K$ is uniformly Lipschitz, since translation by $h$
changes a body's volume of symmetric difference by at most $2|h|$ times
its perpendicular projection area, and the scaled volume is bounded below.
For a minimizer $u$ and fixed $0<\eps<1$, the box
$(1-\eps)u+\eps cQ\subset K$ contains $\gg_\eps V$ primitive vectors
with $p_3\ne0$ by the sieve. Each has $g_K(p)\le g_K(u)+O(\eps)$.
Taking $\eps\downarrow0$ after the limit proves the formula in Theorem~\ref{main}.

\newpage
\section{The sharp boundary overlap bound}
Let $\mu$ be the distribution on $\partial K$ of the radial projection of
a uniform point of $K$, and let $\|x\|_K=\min\{t\ge0:x\in tK\}$. Put
\[
 F(K)=\int_K\int_K {\bf1}_K(x-y)\,dy\,dx.
\]
The key identity is
\begin{equation}\label{average}
 \int_{\partial K}g_K(u)\,d\mu(u)=\frac{2F(K)}{3V^2}.
\end{equation}
Indeed, partition the pairs counted by $F(K)$ according to which of
$x,y,x-y$ has largest $K$-norm. Ties have measure zero by slicing, since
norm spheres have zero volume. The three parts have equal measure by
the volume-preserving substitutions $(x,y)\mapsto(y,x)$ and
$(x,y)\mapsto(x,x-y)$ and symmetry of $K$. When $x=tu$ is largest,
the admissible $y$ form $tK\cap(x+tK)$, of volume $t^3Vg_K(u)$.
The radial integration measure for $x$ is $3Vt^2\,dt\,d\mu(u)$ by
scaling cones. Integrating over $0\le t\le1$ proves~\eqref{average}.

\subsection{Why the ball maximizes the integral}
We give the symmetrization argument for this special case of rearrangement.
Fix a centered closed ball containing $K$. Among the origin-symmetric convex
bodies of volume $V$ inside it, maximize $F$, and among maximizers minimize
$\int_K |x|^2\,dx$. These extrema exist. Indeed, from any sequence of such
sets, the distance functions on the containing ball have a uniformly
convergent subsequence by a diagonal argument on a countable dense set
and their common Lipschitz bound. The zero set of the limit is the Hausdorff
limit, by compactness, and is convex and symmetric. Points outside it are
eventually excluded, and every interior point is eventually included by
approximating the vertices of a small enclosing simplex. The boundary has
measure zero (for a full-dimensional body use nested dilations about an
interior point, and otherwise use its affine hull). Dominated convergence
therefore preserves volume, $F$ and the second moment.

Fix any unit direction and center each parallel chord of a minimizer on the
perpendicular plane through zero. The resulting body is convex since chord
length is concave on the projection, remains symmetric and stays in the
containing ball. It has the same volume. For fixed projected coordinates
of $x,y$, write $I,J,L$ for the three chord intervals at those coordinates
and their difference. The contribution to $F$ is
\[
 \int_L |I\cap(J+t)|\,dt.
\]
The integrand is a nonincreasing function of the distance from the difference of the
centers, by the interval overlap formula. Thus centering all three intervals
can only increase this integral. Meanwhile centering a chord of length $l$
and midpoint coordinate $b$ decreases the second moment by $lb^2$.
By extremality the body agrees almost everywhere with its centered version,
hence everywhere since both are closures of their interiors. It is invariant
under reflection in every plane through the origin, so it is a ball.

For the unit ball the boundary overlap consists of two caps with total volume
$2\pi\int_{1/2}^1(1-t^2)\,dt=5\pi/12$, a fraction $5/16$ of the ball.
By~\eqref{average}, $\min_{\partial K}g_K\le\int g_K\,d\mu\le5/16$,
with equality for balls. This completes the proof of Theorem~\ref{main}.

\subsection*{Attribution}
The proofs and writing of this article are due to ChatGPT Astra 6.3.


\begin{thebibliography}{1}

\bibitem{AIKN}
Jin Akiyama, Hiro Ito, Midori Kobayashi, and Gisaku Nakamura.
\newblock Arrangements of {$n$} points whose incident-line-numbers are at most
  {$n/2$}.
\newblock {\em Graphs and Combinatorics}, 27(3):321--326, 2011.

\bibitem{BMP}
Peter Brass, William Moser, and J{\'a}nos Pach.
\newblock {\em Research Problems in Discrete Geometry}.
\newblock Springer, New York, 2005.

\bibitem{Dirac}
G.~A. Dirac.
\newblock Collinearity properties of sets of points.
\newblock {\em The Quarterly Journal of Mathematics}, 2:221--227, 1951.

\bibitem{Felsner}
Stefan Felsner.
\newblock {\em Geometric Graphs and Arrangements: Some Chapters from
  Combinatorial Geometry}.
\newblock Vieweg, Wiesbaden, 2004.

\bibitem{Grunbaum}
Branko Gr{\"u}nbaum.
\newblock {Dirac}'s conjecture concerning high-incidence elements in
  aggregates.
\newblock {\em Geombinatorics}, 20(2):48--55, 2010.

\bibitem{Hughes}
Tyler~B. Hughes.
\newblock Real point sets with few lines through every point: All {$n\ge 8$}
  and twelve modulo-60 families.
\newblock Hexagon 2612.00175v1, 2026.

\bibitem{LPS}
Ben Lund, George~B. Purdy, and Justin~W. Smith.
\newblock A pseudoline counterexample to the strong {Dirac} conjecture.
\newblock {\em The Electronic Journal of Combinatorics}, 21(2):P2.31, 2014.

\bibitem{Silva}
Tom{\'a}s S.~R. Silva.
\newblock A sporadic simplicial arrangement of 51 lines.
\newblock arXiv:2610.28874v2, 2026.

\end{thebibliography}
\end{document}